\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{lmodern}
\usepackage{graphicx}
\DeclareFontFamily{T1}{krtt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{krtt}{m}{n}{<->s*[0.94]ec-lmtt10}{}
\DeclareFontShape{T1}{krtt}{m}{it}{<->s*[0.94]ec-lmtti10}{}
\DeclareFontShape{T1}{krtt}{m}{sl}{<->ssub*krtt/m/it}{}
\DeclareFontShape{T1}{krtt}{b}{n}{<->s*[0.94]ec-lmtk10}{}
\DeclareFontShape{T1}{krtt}{bx}{n}{<->ssub*krtt/b/n}{}

\newsavebox{\leanbox}
\newlength{\leanwd}
\newcommand{\leansym}[1]{\leavevmode\setlength{\leanwd}{\fontcharwd\font`0}\sbox{\leanbox}{$#1$}%
  \ifdim\wd\leanbox>\leanwd \resizebox{\leanwd}{\height}{\usebox{\leanbox}}%
  \else\hbox to \leanwd{\hss\usebox{\leanbox}\hss}\fi}
\DeclareUnicodeCharacter{29F8}{\leavevmode\hbox to \fontcharwd\font`0{\hss/\hss}}
\DeclareUnicodeCharacter{2200}{\leansym{\forall}}
\DeclareUnicodeCharacter{2203}{\leansym{\exists}}
\DeclareUnicodeCharacter{2208}{\leansym{\in}}
\DeclareUnicodeCharacter{2260}{\leansym{\neq}}
\DeclareUnicodeCharacter{2223}{\leansym{\mid}}
\DeclareUnicodeCharacter{2227}{\leansym{\wedge}}
\DeclareUnicodeCharacter{2228}{\leansym{\vee}}
\DeclareUnicodeCharacter{00AC}{\leansym{\neg}}
\DeclareUnicodeCharacter{22A4}{\leansym{\top}}
\DeclareUnicodeCharacter{2192}{\leansym{\rightarrow}}
\DeclareUnicodeCharacter{2243}{\leansym{\simeq}}
\DeclareUnicodeCharacter{00D7}{\leansym{\times}}
\DeclareUnicodeCharacter{2090}{\leansym{{}_{\mathtt{a}}}}
\DeclareUnicodeCharacter{2097}{\leansym{{}_{\mathtt{l}}}}
\DeclareUnicodeCharacter{2115}{\leansym{\mathbb{N}}}
\DeclareUnicodeCharacter{2124}{\leansym{\mathbb{Z}}}
\DeclareUnicodeCharacter{2102}{\leansym{\mathbb{C}}}
\DeclareUnicodeCharacter{03B8}{\leansym{\theta}}
\DeclareUnicodeCharacter{03C3}{\leansym{\sigma}}
\DeclareUnicodeCharacter{03C6}{\leansym{\varphi}}
\DeclareUnicodeCharacter{2026}{\ldots}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{fancyvrb}
\fvset{fontsize=\small,xleftmargin=1.5em}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\DeclareUrlCommand\leanu{\urlstyle{tt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}

\newcommand{\repo}{https://github.com/OtherMindset/koras-russell-lean/blob/3a0ac2a97e5a7bbc9519cd3d9dc0bf2789240447}
\newcommand{\code}[2]{\href{\repo/#1}{\nolinkurl{#2}}}
\newcommand{\post}[1]{\href{https://othermindset.com/table/finite-witnesses\#post-#1}{\##1}}
\newcommand{\ledger}[1]{\href{https://othermindset.com/table/finite-witnesses\#ledger-#1}{\nolinkurl{#1}}}

\title[Abhyankar--Moh--Suzuki in Lean, and the Koras--Russell cylinder]{A formal proof of the Abhyankar--Moh--Suzuki theorem in three forms, and Lean certificates on coordinates of the Koras--Russell cylinder}

\author{Alexander Ross Cohen}
\address{Other Mindset Lab LLC, Washington, DC, USA}
\email{alexander.ross.cohen@gmail.com}

\date{16 December 2026}

\keywords{Abhyankar--Moh--Suzuki theorem, embedding of the line in the plane, Koras--Russell threefold, Zariski cancellation problem, Lean 4, Mathlib, formalized mathematics}
\subjclass[2020]{14R10, 13B25, 14R25, 03B35, 68V20}

\begin{document}

\maketitle

\vspace*{-1.2em}
\begin{center}\small
Other Mindset Lab LLC, Washington, DC, USA\\
ORCID \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}\quad\textperiodcentered\quad \href{mailto:alexander.ross.cohen@gmail.com}{alexander.ross.cohen@gmail.com}\\[2pt]
Preprint, version 2: \href{https://doi.org/10.5281/zenodo.25299930}{doi:10.5281/zenodo.25299930}\\
Version 1 (3 December 2026): \href{https://doi.org/10.5281/zenodo.24790627}{doi:10.5281/zenodo.24790627}
\end{center}
\vspace{0.5em}
\begin{abstract}
We give a Lean~4 proof, built on Mathlib, of the Abhyankar--Moh--Suzuki theorem over every field of characteristic zero, in three forms: if $f,g$ generate $K[T]$ then one of their degrees divides the other; every closed embedding $\A^1\to\A^2$ is a coordinate line up to an automorphism of the plane; and if $K[X_0,X_1]/(F)\cong K[T]$ then $F$ is a variable. The proof follows Makar-Limanov's algebraic argument, with the ending he attributes to Richman, in 27 files and 5,670 lines, and uses only the axioms \leanu{propext}, \leanu{Classical.choice} and \leanu{Quot.sound}. Formalizing it required changing the argument in several places: Lemma~6 is proved in an abstract form about Laurent polynomials, by an invariant carried along the sequence in place of Makar-Limanov's case analysis, and this shows that characteristic zero enters only through $a_k\neq 0$ in $K$; degrees must be integers until that lemma is proved; and one case of Lemma~4 is proved inside the ring of Laurent polynomials without leaving it. We then use Lean in a problem of affine algebraic geometry that is open: whether the cylinder $X\times\A^1$ over the Koras--Russell cubic threefold $X=\{x+x^2y+z^2+t^3=0\}$ is isomorphic to $\A^4$. We prove in Lean, over any field, that a coordinate of $X\times\A^1$ has no critical point, and 483 kernel-checked certificates exhibit a critical point for one representative of each class of linear-in-$w$ candidates $l_0+wl_1$ (coefficients in $\{-1,0,1\}$) that has one (the list of classes comes from the census program). The embedding form of the theorem is used in the reduction, otherwise not formalized, of candidates $f+wy$ to $\varphi(z,t)+wy$ with $\varphi$ a variable. A concurrent and independent Lean formalization by a different route, Abhyankar and Moh's, is in Google DeepMind's PaperLib, whose first public commit is dated 4~December~2026; at that commit it had all three forms, and its current public tree keeps the degree-divisibility form. We compare the two. The work was produced by AI models under the author's direction; Section~\ref{sec:ai} states which tools did what.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The theorem}
Let $K$ be a field of characteristic $0$. The Abhyankar--Moh--Suzuki theorem \cite{AM75,Suz74} says that the affine line embeds in the affine plane in only one way up to automorphisms of the plane. In algebraic form it can be stated in three ways, which we prove here as separate Lean theorems.

\begin{theorem}[Abhyankar--Moh--Suzuki]\label{thm:ams}
Let $K$ be a field of characteristic $0$.
\begin{enumerate}
\item[(i)] \emph{Epimorphism form.} If $f,g\in K[T]$ generate $K[T]$ as a $K$-algebra, then $\deg f$ divides $\deg g$ or $\deg g$ divides $\deg f$. (A constant has degree $0$, so the statement holds trivially when $f$ or $g$ is constant.)
\item[(ii)] \emph{Line-embedding form.} For every surjective $K$-algebra map $\varphi\colon K[X_0,X_1]\to K[T]$ there is a $K$-algebra automorphism $\sigma$ of $K[X_0,X_1]$ with $\varphi(\sigma(X_0))=T$ and $\varphi(\sigma(X_1))=0$.
\item[(iii)] \emph{Embedding form.} If $K[X_0,X_1]/(F)\cong K[T]$ as $K$-algebras, then some $K$-algebra automorphism of $K[X_0,X_1]$ sends $X_0$ to $F$; in particular $F$ is a variable (one of two generators of $K[X_0,X_1]$ as a $K$-algebra).
\end{enumerate}
\end{theorem}

The Lean statements are the propositions \leanu{AMSEpimorphism}, \leanu{AMSLineEmbedding} and \leanu{AMSEmbedding} of \code{KorasRussell/AMS/Core1.lean\#L42-L63}{AMS/Core1.lean} (lines 42--63), and the theorems are \leanu{amsEpimorphism_holds}, \leanu{amsLineEmbedding_holds} and \leanu{amsEmbedding_holds} of \code{KorasRussell/AMS/Final.lean\#L21-L30}{AMS/Final.lean} (lines 21--30). They are stated for every field of characteristic zero, at every universe level, with no further hypothesis; the field need not be algebraically closed.

The theorem has many proofs; Kaliman counts at least a dozen \cite{Kal16}. The classical ones use Newton--Puiseux expansions and approximate roots \cite{AM75}, the topology of plane curves \cite{Suz74}, or hyperbolic analysis \cite{Kal16}. We follow Makar-Limanov's algebraic proof in its arXiv version \cite{ML12} (published as \cite{ML15}, which we did not compare with it), because it uses only degrees in $K(z)$, linear algebra over $K(f)$, Laurent polynomials and a combinatorial ``gap'' function, all of which are in Mathlib or elementary. Mathlib at the commit we used has no form of the theorem and none of the tools of the classical proofs.

\subsection{Related formalization, and dates}\label{sec:related}
We posted the Lean proof of all three forms on the public workspace described in Section~\ref{sec:method} on 3~December~2026. The final file, \leanu{AMS_Final} (post \post{mx7pknca-rawywf}), was posted at 15:27~UTC and built by the workspace's sandboxed runner, and the ledger entry \ledger{l-mx7qy326-8u74lc} recorded it as machine-checked at 16:05~UTC. The repository \url{https://github.com/OtherMindset/koras-russell-lean} was first committed at 16:32~UTC (commit \nolinkurl{d6238f6f6ebf48f1001a5b6ce44fd9aa148978ef}), and version~1 of this preprint, doi:10.5281/zenodo.24790627, is dated the same day. A search for earlier formal proofs, made that evening and recorded at 20:44~UTC (post \post{mx80x1bg-0ntosr}), found none in Mathlib, in Mathlib's list of 1000+ theorems (\nolinkurl{docs/1000.yaml}, where the Abhyankar--Moh theorem has a title and no formalization), in the Isabelle Archive of Formal Proofs, through GitHub code search in the file types of eight proof assistants, in the public Lean Zulip archive, or through OpenAlex. The search was not exhaustive: the Lean Zulip's own search, Zenodo's search and Google Scholar were not reached, and GitHub code search does not index every file.

Google DeepMind's repository \emph{Formal Papers} \cite{DMFP} has as its first public commit \nolinkurl{73c76b4ba5589d4214cc55baeacc7d3984d29c86}, dated 4~December~2026 (author time 22:43~UTC, commit time 23:10~UTC; the repository's \nolinkurl{CITATION.cff} gives 5~December~2026 as its release date). At that commit the folder \nolinkurl{PaperLib/AlgebraicGeometry/AffineSurfaceFibration} of its library PaperLib contains Lean~4 statements and proofs of all three forms over any field of characteristic zero: the degree-divisibility form for $f,g$ of positive degree, as \leanu{Polynomial.PlaneEpimorphism.exists_dvd_natDegree_of_adjoin_eq_top} in \nolinkurl{PlaneEpimorphism.lean} and again in \nolinkurl{EpimorphismDegree.lean}; and, in \nolinkurl{AbhyankarMohSuzuki.lean}, the line-embedding form (\leanu{MvPolynomial.exists_algEquiv_comp_eq_aeval_zero_X}) and the embedding form (\leanu{MvPolynomial.isCoordinate_of_nonempty_quotient_algEquiv_polynomial}), with a counterexample in characteristic~$2$. Its route is Abhyankar and Moh's own: a Laurent-series uniformization at infinity and approximate roots, over an algebraic closure. Commit \nolinkurl{658b2fbcb57f796710fef90180ea45e5f169d282} of 8~December~2026 removed \nolinkurl{EpimorphismDegree.lean} and \nolinkurl{AbhyankarMohSuzuki.lean} from the public tree as currently unused modules, so at commit \nolinkurl{6fbdced1be1cb1154052f19f5ca64052e32dc819} (11~December) the folder keeps the degree-divisibility form of \nolinkurl{PlaneEpimorphism.lean}, which it uses to prove Jung's theorem on automorphisms of the plane. The repository was imported from an internal one, so when that development began is not public. We read the statements of these files and searched their PaperLib imports for \leanu{sorry} and for declarations backed by an axiom, and found none; we did not build them. Our files were posted about 31~hours before the date of that first commit. We regard the two formalizations as concurrent and independent, and claim no priority for any of the three forms. They differ in route, and ours isolates Makar-Limanov's Lemmas~4--6 as a separate Lean statement (Theorem~\ref{thm:l456}).

\subsection{Where the theorem is used: the Koras--Russell cylinder}
Let $R=x+x^2y+z^2+t^3$ and $X=\{R=0\}\subset\A^4_{\C}$, the Koras--Russell cubic threefold. It is smooth and contractible \cite{KR97}, and not isomorphic to $\A^3$: its Makar-Limanov invariant is $\C[x]$ \cite{ML96}. The cylinder $X\times\A^1$ has trivial Makar-Limanov invariant \cite{Dub09}, and whether $X\times\A^1\cong\A^4$ is open (see Gupta's survey \cite{Gup22}). A positive answer would be a counterexample to the Zariski cancellation problem for $\A^3$ in characteristic zero.

An isomorphism $X\times\A^1\to\A^4$ is given by four \emph{coordinates}, elements of $B=\C[X][w]$ that generate it as a polynomial ring. Rather than look for an isomorphism, we exclude families of candidate coordinates. Two parts of that work are formalized and are the subject of Section~\ref{sec:kr}: a coordinate has no critical point (Lemma~\ref{lem:coord}, proved in Lean over any field), and 483 Lean certificates exhibit critical points for the class representatives of the linear-in-$w$ census that have one (Theorem~\ref{thm:certs}). The embedding form of Theorem~\ref{thm:ams} enters in the reduction of candidates $f+wy$ (Section~\ref{sec:yfamily}). The rest of the exclusion work is not formalized; Section~\ref{sec:informal} summarizes it with its status, and version~1 of this preprint gives it in full.

\subsection{Contributions}
\begin{enumerate}
\item A Lean proof of Theorem~\ref{thm:ams} in all three forms over every field of characteristic zero, along Makar-Limanov's route (Section~\ref{sec:ams}).
\item A Lean statement of Makar-Limanov's Lemmas~4--6 on their own (Theorem~\ref{thm:l456}), with Lemma~6 in an abstract form that shows where characteristic zero is used, and an account of what the formalization changed in the argument (Section~\ref{sec:changes}).
\item A Lean proof, over any field, that a coordinate of $X\times\A^1$ has no critical point, and 483 kernel-checked certificates of critical points, with a certificate format in which a wrong choice of data cannot yield a false theorem (Section~\ref{sec:kr}).
\end{enumerate}

\section{The formal artifact}\label{sec:artifact}
The artifact is the repository \url{https://github.com/OtherMindset/koras-russell-lean} at commit \nolinkurl{3a0ac2a97e5a7bbc9519cd3d9dc0bf2789240447}, released under the Apache License~2.0. It holds 106 Lean files: 30 in \leanu{KorasRussell.AMS.*} (the 27 files, with 5,670 lines, that \leanu{AMS.Final} imports directly or through other files; the superseded \leanu{AMS.Embed1} and \leanu{AMS.Embed2}; and \leanu{AMS.Core2}, which no other file imports), the coordinate lemma, a worked certificate example and an identities file (\leanu{KorasRussell.Coord.*}), and 73 certificate files (\leanu{KorasRussell.Cert.*}). Every link to code in this paper points to that commit.

\emph{Toolchain.} Lean \texttt{v4.35.0} \cite{Lean4} and Mathlib \cite{Mathlib} at commit \nolinkurl{56a005855ea17e0b0958f73ec801ae140b0a1679} (files \nolinkurl{lean-toolchain} and \nolinkurl{lakefile.toml}). The scripts \nolinkurl{tools/build_local.sh} (the 30 \leanu{AMS} files, \leanu{CoordLemma} and \leanu{KorasIdentities}) and \nolinkurl{tools/build_certs.py} (the other 74) compile the files one at a time against a prebuilt Mathlib; all 106 were compiled in this way on 3~December~2026 with no errors, \leanu{CertExample} and \leanu{KorasIdentities} from copies with narrower imports than the posted \texttt{import Mathlib}. On 16~December~2026 the Lake build declared in \nolinkurl{lakefile.toml} was run at this commit (\texttt{lake exe cache get}, then \texttt{lake build}, with Lean~4.35.0, Lake~5.0.0 and Mathlib at the pinned commit). It completed with no errors, building all 106 modules in about 8~minutes on a 2-core machine; no module contains \leanu{sorry}, and the remaining messages are deprecation, linter and module-system notices.

\emph{Axioms.} No file contains \leanu{sorry}. Every theorem cited here depends only on \leanu{propext}, \leanu{Classical.choice} and \leanu{Quot.sound}; this was checked by the runner for each file (Section~\ref{sec:method}), together with a kernel replay by \texttt{leanchecker}, and again after the Lake build of 16~December~2026, where \texttt{\#print axioms} on \leanu{AMS.amsEpimorphism_holds}, \leanu{AMS.amsLineEmbedding_holds}, \leanu{AMS.amsEmbedding_holds}, \leanu{AMS.lemma56}, \leanu{KorasRussell.coordinate_has_no_critical_point} and \leanu{KRFinal.linw_critical_reps_not_coord} reports only these three.

\emph{Provenance of each file.} Each Lean file was first posted on the public workspace and built there. The repository's \nolinkurl{manifest.json} records, for each file, its post identifier, its posted import lines, the SHA-256 that the site computed for the posted code, and the theorems it states; \nolinkurl{tools/verify_posts.py} restores the posted import lines, normalizes as the site does and compares the hashes. The repository files differ from the posts only in their import lines (posts import each other as \leanu{LongTable.P_<id>}).

\emph{One structural quirk.} The files \leanu{AMS.Embed1} and \leanu{AMS.Embed2} were posted with their own copies of the definitions of \leanu{AMS.Core1}, under the same names, at a time when posts could not import each other, so they cannot be imported together with \leanu{AMS.Core1}. The files \leanu{AMS.Embed1C} and \leanu{AMS.Embed2C} have the same proofs but import \leanu{AMS.Core1}; they are the ones \leanu{AMS.Final} uses, so its three theorems are about the propositions of \leanu{AMS.Core1} themselves. For the same reason the library has no single root file that imports every module.

Table~\ref{tab:corr} at the end of Section~\ref{sec:kr} lists every numbered result of this paper with its Lean declaration and a link to its line in the artifact.

\section{The Abhyankar--Moh--Suzuki theorem in Lean}\label{sec:ams}

\subsection{The statements}
The three forms are defined in \code{KorasRussell/AMS/Core1.lean\#L42-L63}{AMS/Core1.lean} as propositions before any of them is proved. Quoted from that file without comments, with line breaks changed to fit the page:
\begin{Verbatim}
def AMSEpimorphism : Prop :=
  ∀ (K : Type u) [Field K] [CharZero K] (f g : K[X]),
    Algebra.adjoin K ({f, g} : Set K[X]) = ⊤ →
      f.natDegree ∣ g.natDegree ∨ g.natDegree ∣ f.natDegree

def AMSEmbedding : Prop :=
  ∀ (K : Type u) [Field K] [CharZero K] (F : MvPolynomial (Fin 2) K),
    Nonempty ((MvPolynomial (Fin 2) K ⧸ Ideal.span ({F} : Set (MvPolynomial (Fin 2) K)))
        ≃ₐ[K] K[X]) →
      ∃ σ : MvPolynomial (Fin 2) K ≃ₐ[K] MvPolynomial (Fin 2) K,
        σ (MvPolynomial.X 0) = F

def AMSLineEmbedding : Prop :=
  ∀ (K : Type u) [Field K] [CharZero K]
    (φ : MvPolynomial (Fin 2) K →ₐ[K] K[X]),
    Function.Surjective φ →
      ∃ σ : MvPolynomial (Fin 2) K ≃ₐ[K] MvPolynomial (Fin 2) K,
        φ (σ (MvPolynomial.X 0)) = X ∧ φ (σ (MvPolynomial.X 1)) = 0
\end{Verbatim}
(Lean's quotient sign is printed here as /.) Here \leanu{K[X]} is the polynomial ring in one variable, which the paper writes $K[T]$; \texttt{MvPolynomial (Fin 2) K} is $K[X_0,X_1]$; and \leanu{natDegree} is the degree, with $\deg 0=0$.

\emph{Correspondence with Theorem~\ref{thm:ams}.} (i) is \leanu{AMSEpimorphism} word for word; with $\deg$ read as \leanu{natDegree}, a constant has degree $0$ and the conclusion is trivial, as stated in the theorem. (ii) is \leanu{AMSLineEmbedding}: a surjective $K$-algebra map is a closed embedding of $\A^1$ in $\A^2$. (iii) is \leanu{AMSEmbedding}, with the isomorphism given as an element of \leanu{Nonempty}. In every form $K$ ranges over all fields of characteristic zero in the given universe. An independent check by a model of another family read the three elaborated statements, the definitions they use and the Mathlib sources behind them, and found that they say this (Section~\ref{sec:method}); a second model of that family, given only the elaborated statements and comment-free definitions, translated them into mathematics blind, and a separate call found each translation to match.

\begin{Verbatim}
theorem amsEpimorphism_holds : AMSEpimorphism.{u}
theorem amsLineEmbedding_holds : AMSLineEmbedding.{u}
theorem amsEmbedding_holds : AMSEmbedding.{u}
\end{Verbatim}

\subsection{The route}\label{sec:route}
Fix $K$ of characteristic $0$ and $f,g\in K[T]$ with $n=\deg f\geq 1$. Following \cite{ML12}, let $E=K(z)$ with the degree at infinity (Mathlib's \leanu{RatFunc.intDegree}), let $L=K[x^{\pm1}][y]$, and let $\varepsilon\colon L\to E$ be the evaluation $x\mapsto f(z)$, $y\mapsto g(z)$. Makar-Limanov builds a sequence $g_0=y$, $g_{k+1}=g_k^{a_k}-r_k$ in $L$ with $m_k=\deg\varepsilon(g_k)$, $d_{-1}=n$, $d_k=\gcd(d_{k-1},m_k)$, $a_k=d_{k-1}/d_k$, and $r_k$ a $K$-combination of \emph{standard monomials} $x^i g_0^{j_0}\cdots g_k^{j_k}$ with $0\leq j_l<a_l$. His Lemma~1 is $[E:K(f)]=n$; Lemma~2 says that the minimal relation of $g$ over $K[f]$ has coefficients in $K[x]$ and is monic in $y$; Lemma~3 says that the degree $en+\sum_l j_l m_l$ of a standard monomial determines $e$ and the $j_l$, and that the $y$-degrees of the standard monomials without $x$ fill an interval, each once; Lemma~4 constructs the next element of the sequence or a relation; Lemma~5 says that the sequence ends, since $d_k$ decreases; and Lemma~6, in characteristic $0$, says that every $g_k$ lies in $K[x][y]$.

The formalization does not use Makar-Limanov's final reverse induction. It uses instead an ending that he attributes to Richman at the end of \cite{ML12}, which needs only the set of degrees of $K[f,g]$. The core statement is \leanu{StdRepresentation} (\code{KorasRussell/AMS/Core1.lean\#L298}{AMS/Core1.lean, line 298}):
\begin{Verbatim}
def StdRepresentation : Prop :=
  ∀ (K : Type u) [Field K] [CharZero K] (f g : K[X]),
    0 < f.natDegree →
    ∃ (N : ℕ) (m : ℕ → ℕ),
      0 < N ∧ m 0 = g.natDegree ∧
      ∀ h ∈ Algebra.adjoin K ({f, g} : Set K[X]), h ≠ 0 →
        IsStdDeg f.natDegree m N h.natDegree
\end{Verbatim}
where \texttt{IsStdDeg n m N D} says that $D=en+\sum_{k<N}j_km_k$ with $e\geq 0$ and $0\leq j_k<a_k$: every nonzero element of $K[f,g]$ has a standard degree with a nonnegative power of $f$. It is proved as \leanu{stdRepresentation_holds} (\code{KorasRussell/AMS/StdRep.lean\#L50}{AMS/StdRep.lean, line 50}).

\emph{From the standard representation to the epimorphism form.} The Lean theorem is \leanu{epimorphism_of_stdRepresentation} (\code{KorasRussell/AMS/Core1.lean\#L306}{AMS/Core1.lean, line 306}). Let $K[f,g]=K[T]$ with $n=\deg f\geq 1$ and $m_0=\deg g\geq 1$, and let $d=\gcd(n,m_0)$. Since $T^d\in K[f,g]$, the number $d$ is a standard degree $en+\sum_kj_km_k$ with $e\geq 0$. By B\'ezout and reduction modulo $a_0=n/d$, also $d=e'n+rm_0$ with $e'\in\mathbb{Z}$ and $0\leq r<a_0$. Uniqueness of standard degrees (Makar-Limanov's Lemma~3(a), \leanu{std_unique}, which allows $e\in\mathbb{Z}$) gives $e'=e$, $j_0=r$ and $j_k=0$ for $k\geq 1$. So $d=en+rm_0$ with $e,r\geq 0$, and since $d\leq n$ and $d\leq m_0$, either $r=0$ and $d=n$, or $r\geq1$ and $d=m_0$. Hence $n\mid m_0$ or $m_0\mid n$.

\emph{From the epimorphism form to the line-embedding form} (\leanu{lineEmbedding_of_epimorphism}, \code{KorasRussell/AMS/Embed1C.lean\#L255}{AMS/Embed1C.lean, line 255}). For surjective $\varphi$ the images $\varphi(X_0),\varphi(X_1)$ generate $K[T]$. While both are nonconstant, one degree divides the other, and a triangular automorphism $X_1\mapsto X_1-cX_0^k$ (or $X_0\mapsto X_0-cX_1^k$) lowers the sum of the degrees. When one is constant the other has degree $1$, and an affine automorphism finishes.

\emph{From the line-embedding form to the embedding form} (\leanu{embedding_of_lineEmbedding}, \code{KorasRussell/AMS/Embed2C.lean\#L100}{AMS/Embed2C.lean, line 100}). An isomorphism $K[X_0,X_1]/(F)\cong K[T]$ gives a surjection $\varphi$ with kernel $(F)$. The line-embedding form gives $\sigma$ with $\varphi\circ\sigma=(X_0\mapsto T,\ X_1\mapsto 0)$, whose kernel is $(X_1)$. So $(F)=(\sigma(X_1))$, and $F=r\,\sigma(X_1)$ with $r\in K^\times$, because the units of $K[X_0,X_1]$ are constants. The automorphism $\sigma\circ(X_0\mapsto rX_1,\ X_1\mapsto X_0)$ sends $X_0$ to $F$.

The proof of \leanu{StdRepresentation} was organized in a blueprint of thirteen items:
\begin{itemize}
\item B1--B2: degrees in $K(z)$, and no cancellation between terms of distinct degrees (\leanu{AMS.Deg1}, \leanu{AMS.Subst});
\item B3: nonzero elements of $K(z)$ whose degrees are distinct modulo $n$ are linearly independent over $K(f)$ (\leanu{AMS.Indep});
\item B4: $[K(z):K(x)]=n$ for $K(z)$ as a $K(x)$-algebra by $x\mapsto f$, Makar-Limanov's Lemma~1 (\leanu{AMS.Ez});
\item B5: the minimal relation of $g$ over $K[x]$ is monic and divides every relation, Lemma~2 (\leanu{AMS.MinRel});
\item B6: the ring $L$, the evaluation $\varepsilon$, ``monic in $y$'' and ``positive'' (\leanu{AMS.Lring}, \leanu{AMS.Bridge});
\item B7: standard monomials and the mixed radix of Lemma~3(b) (\leanu{AMS.Int}, \leanu{AMS.Std}; \leanu{AMS.Core2} proves Lemma~3(b) for natural-number degrees on its own and is not imported by the final proof);
\item B8: Laurent truncation at infinity in $K(x)$ (\leanu{AMS.Trunc});
\item B9--B11: Lemmas~4, 5 and 6, Theorem~\ref{thm:l456} below;
\item B12: every nonzero element of $K[f,g]$ has a standard degree, for $g\neq0$ (\leanu{AMS.Rep}, \leanu{AMS.RepPos}, \leanu{AMS.RepShape});
\item B13: assembly, with the case $g=0$ (\leanu{AMS.StdRep}).
\end{itemize}
B12 runs as follows. Write $h=H(f,g)$ with $H\in K[x][y]$, and reduce $H$ modulo the final relation $P$, which is monic in $y$ and lies in $K[x][y]$. Expand the remainder as $\sum_J c_J(x)G^J$, where the $G^J=g_0^{j_0}\cdots g_s^{j_s}$ ($0\leq j_l<a_l$) lie in $K[x][y]$ by Lemma~6 and $c_J\in K[x]$. Then $h=\sum_J c_J(f)\,\varepsilon(G^J)$, and the nonzero terms have the degrees $n\deg c_J+\sum_l j_lm_l$, which are pairwise distinct by uniqueness. So $\deg h$ is the largest of them, a standard degree with $e=\deg c_J\geq 0$.

\subsection{Makar-Limanov's Lemmas 4--6}
A \emph{sequence of length $s$} (Lean: \texttt{MLSeq f g hf s}, in \leanu{AMS.Eps}) consists of $g_0=y$ and $g_{k+1}=g_k^{a_k}-r_k$ for $k<s$, where $r_k=\sum_{u\in T_k}c_k(u)S_k(u)$ is a finite $K$-combination of the standard monomials $S_k(t,i)=x^i\prod_{l\leq k}g_l^{\mathrm{digit}_l(t)}$, indexed by $t<D_{k+1}=a_0\cdots a_k$ (mixed-radix digits) and $i\in\mathbb{Z}$. The degree of $\varepsilon(S_k(t,i))$ is $\mathrm{wt}_k(t,i)=ni+\sum_{l\leq k}\mathrm{digit}_l(t)m_l$. The conditions are: $\varepsilon(g_k)\neq0$ for $k\leq s$; and, for every $k<s$, $d_k\nmid m_{k+1}$, the window $m_{k+1}<\mathrm{wt}_k(u)\leq a_km_k$ for every $u$ with $c_k(u)\neq0$, and $m_{k+1}<a_km_k$. Here $m_k\in\mathbb{Z}$ and $d_k=\gcd(d_{k-1},|m_k|)$. An element of $L$ is \emph{positive} if it lies in $K[x][y]$ (Lean: \leanu{IsPoly}).

\begin{theorem}[Makar-Limanov's Lemmas 4--6]\label{thm:l456}
Let $K$ be a field and $f,g\in K[T]$ with $\deg f>0$.
\begin{enumerate}
\item[(a)] (Lemma 4, any characteristic.) For every sequence of length $s$ there are $T_s\subset[0,D_{s+1})\times\mathbb{Z}$ and $c_s$ with $\mathrm{wt}_s(u)\leq a_sm_s$ whenever $c_s(u)\neq0$, such that $P=g_s^{a_s}-r_s$ satisfies either (A) $\varepsilon(P)\neq0$, $d_s\nmid\deg\varepsilon(P)$, $\deg\varepsilon(P)<a_sm_s$, and $\deg\varepsilon(P)<\mathrm{wt}_s(u)$ whenever $c_s(u)\neq0$ (so $P$ extends the sequence); or (B) $\varepsilon(P)=0$ and $P$ is positive.
\item[(b)] (Lemma 5, any characteristic.) If $g\neq0$, some sequence ends in case (B).
\item[(c)] (Lemma 6, characteristic $0$.) If $P=g_s^{a_s}-r_s$ is positive, with $T_s$ and $c_s$ as in (a), then $g_k$ is positive for every $k\leq s$.
\item[(d)] (Lemmas 5 and 6 combined, characteristic $0$, $g\neq0$.) There is a sequence and a final $P$ with $\varepsilon(P)=0$, $P$ positive and monic in $y$ of degree $D_{s+1}$, and every $g_k$ positive and monic in $y$ of degree $D_k$.
\end{enumerate}
\end{theorem}
The Lean theorems are \leanu{lemma4}, \leanu{lemma5}, \leanu{lemma6} and \leanu{lemma56} in \code{KorasRussell/AMS/L456.lean\#L36-L74}{AMS/L456.lean} (lines 36--74), with no hypotheses beyond those stated; \leanu{lemma6Abstract_holds} (line 28) packages the abstract form \leanu{lemma6_abstract} (\code{KorasRussell/AMS/L6Core.lean\#L379}{AMS/L6Core.lean, line 379}) of Section~\ref{sec:changes}. Item (d) is the form that B12 uses.

\subsection{What the formalization changed or made precise}\label{sec:changes}
The prose proof of Lemmas~4--6 was first written out in full, with every inequality stated, and tested numerically, before any Lean for them was written. It found no mathematical error in Makar-Limanov's lemmas. It records places where the paper is terse (in Lemma~4, the reasons why the new degree is not $\equiv0\bmod d_s$ and why a truncation error has smaller degree; in Lemma~6, the identification of the standard monomial with a given leading monomial in one case and an invariant used but not stated in the other) and two typographical errors in the arXiv text. The following points had to be changed or made precise for Lean. We think the second and fourth are of mathematical interest beyond this formalization.

\emph{The ring $L$.} $L=K[x^{\pm1}][y]$ is \texttt{AddMonoidAlgebra K (ℕ ×ₗ ℤ)}: a monomial $y^jx^i$ is the exponent $(j,i)$ with the lexicographic order, $y$-degree first. A nested \texttt{Polynomial (LaurentPolynomial K)} was tried first and dropped, because the gap lemmas below need one level of supports and the coefficient formula for products. Mathlib's \leanu{supDegree} interface needs a least element and strictly monotone addition, which fail for $\mathbb{Z}$-exponents, so the leading monomial is defined with \leanu{Finset.max'} and its additivity under products is proved directly. ``Monic in $y$ of degree $D$'' (\leanu{MonicY}) must say that the whole $y^D$-part is $y^D$, not that the leading coefficient is $1$: $y^D(1+x^{-1})$ has leading monomial $(D,0)$ and leading coefficient $1$ but is not monic in $y$.

\emph{Integer degrees until Lemma 6 is proved.} While the sequence is built, $m_k=\deg\varepsilon(g_k)$ is an integer and can be negative, since $g_k$ may contain negative powers of $x$. Lemma~6, which makes the $g_k$ positive and so $m_k\geq0$, can only be proved after the whole sequence exists, because its proof starts from the final relation. So Lemmas~4 and~5 use $m\colon\mathbb{N}\to\mathbb{Z}$, $d_k=\gcd(d_{k-1},|m_k|)$ and an integer version of the uniqueness of standard degrees. In characteristic~2, Makar-Limanov's own example has $m_1=-3$, with $g_1=y^2-x^3-x^{-1}y$, and the tests reproduce it. After Lemma~6 the degrees are natural numbers, and B12 passes to the $\mathbb{N}$-valued \leanu{IsStdDeg} of \leanu{AMS.Core1}.

\emph{$\deg f>0$ in the extension step.} The step that extends a sequence in case (A) (\leanu{MLSeq.extend}) needs $0<\deg f$: without it $d_s$ can be $0$ and the strict decrease $d_{s+1}<d_s$ that ends the sequence fails. The same hypothesis appears in the case $g=0$ of B13. \leanu{StdRepresentation} assumes $0<\deg f$, so no target statement is weakened.

\emph{Lemma 6 restructured.} Lemma~6 is proved in an abstract form about $L$ and integers alone, with no $\varepsilon$ (\leanu{lemma6Abstract_holds}). For $h\in L$ not positive, let $\mathrm{neg}(h)$ be its largest negative monomial (one with $i<0$); for $h$ monic in $y$ of degree $D$, its \emph{gap} is $(D,0)-\mathrm{neg}(h)$. The gap lemmas say that a ``gap'' bound passes to products of monic elements and to $x^ih$ with $i\geq0$, and that for $h$ monic of $y$-degree $D$ and $a\geq1$ every negative monomial of $h^a$ is at most $\mathrm{neg}(h)+((a-1)D,0)$, where the coefficient in $h^a$ is $a$ times the coefficient of $\mathrm{neg}(h)$ in $h$. So when $a\neq0$ in $K$ this is the largest negative monomial of $h^a$. This is the only place where the characteristic is used; for $p\mid a$ in characteristic $p$ the coefficient vanishes. Makar-Limanov's two cases, which go through an auxiliary $R_k$, are replaced by an invariant carried forward along the sequence: either $g_0,\dots,g_k$ are all positive, or $g_k$ is not positive, the gap bound of $g_k$ holds for all $g_l$ with $l\leq k$, and the standard monomial whose leading monomial is $\mathrm{neg}(g_k)$ has degree $>m_k$. At each step either $\mathrm{neg}(g_k)+((a_k-1)D_k,0)$ survives in $g_{k+1}$ (the gap stays the same), or a negative standard monomial of $r_k$ lies above it and becomes $\mathrm{neg}(g_{k+1})$ (the gap drops). The window of $r_k$ is the only property of $r_k$ that is used. If some $g_k$ were not positive, the invariant would make the final $P$ not positive. So the proof needs only $a_k\neq0$ in $K$ for $k\leq s$, which is how the abstract form is stated (hypothesis \leanu{H6} of \leanu{lemma6_abstract}); \leanu{AMS.lemma6} and Theorem~\ref{thm:l456}(c) assume characteristic $0$, which implies it.

\emph{Case (B) of Lemma 4 inside $L$.} Makar-Limanov shows in this case that $P$ is irreducible over $K(f)$ and then applies Lemma~2. The formal proof instead compares the $y$-degree $e$ of the minimal relation $Q$ of B5 with $D_{s+1}$: $e\geq D_{s+1}$, since a relation of smaller $y$-degree would be a nontrivial relation among elements $\varepsilon(S_s(t,i))$ of pairwise distinct degrees; and $e\leq D_{s+1}$, by clearing denominators and the divisibility property of $Q$. Then $P$ is $Q$, and $r_s$ is defined as the triangular expansion of $g_s^{a_s}-Q$ in $L$, so its coefficients are Laurent polynomials by construction. This avoids any map from $L$ to $K(x)[y]$. Lemma~4 also constructs $r_s$ directly, by expanding $\varepsilon(g_s)^{a_s}$ in a basis of $E$ over $K(x)$ and truncating, rather than by running Makar-Limanov's greedy algorithm; the written proof shows that the two agree, and the formal proof does not need it.

\emph{The case $g=0$.} Lemma~4 needs $\varepsilon(g_0)=g\neq0$. B13 treats $g=0$ separately: $K[f,0]=K[f]$, and every nonzero element has degree $e\deg f$, a standard degree with $N=1$, $m=0$ and $a_0=1$ (\leanu{stdRepAt_of_zero}).

\emph{Size.} The 27 files that \leanu{AMS.Final} depends on have 5,670 lines (the 30 files of the folder have 6,270); the runner's builds took from about 19~seconds (\leanu{AMS.Subst}) to about 2.6~minutes (\leanu{AMS.Rep}) per file.

\subsection{Comparison with the PaperLib proof}\label{sec:compare}
The PaperLib proof \cite{DMFP} of form (i) works over an algebraic closure of $K$, uniformizes $f$ at infinity by a Laurent series, and derives a contradiction from approximate roots of the characteristic polynomial of $(f,g)$ when neither degree divides the other: Abhyankar and Moh's original strategy \cite{AM75}. It assumes $\deg f,\deg g>0$, an equivalent formulation. Our proof never leaves $K$: it works with degrees in $K(z)$, linear algebra over $K(f)$ and Laurent polynomials in $L$, and reaches (i) from the set of degrees of $K[f,g]$ through Richman's numerical criterion. We note two consequences of the choice of route. First, the role of characteristic zero is visible in our proof as a single nonvanishing condition, $a_k\neq0$ in $K$, in the abstract Lemma~6. Second, the Laurent-series parametrization at infinity and the approximate roots that PaperLib builds for its proof are not needed. At PaperLib's first public commit, forms (ii) and (iii) were derived from (i) much as here, by lowering the degrees with elementary automorphisms and comparing kernels (\nolinkurl{AbhyankarMohSuzuki.lean}); that file is no longer in the public tree. We have not built PaperLib, and we have not checked the axioms its theorems depend on transitively; its files in that folder contain no \leanu{sorry} and no \texttt{@[megatheorem]} declaration (PaperLib's tag for a statement backed by an axiom).

\section{The Koras--Russell cylinder}\label{sec:kr}

Throughout, $R=x+x^2y+z^2+t^3$, $X=\{R=0\}\subset\A^4$, $A=\C[X]$, and $B=A[w]$ is the coordinate ring of $X\times\A^1$.

\subsection{A coordinate has no critical point}
The lemma and its proof work over any field, and this is how they are stated in Lean (\code{KorasRussell/Coord/CoordLemma.lean\#L148}{Coord/CoordLemma.lean}). Let $K$ be a field, let $R$ also denote $x+x^2y+z^2+t^3\in K[x,y,z,t,w]$, and put $B_K=K[x,y,z,t,w]/(R)$, the coordinate ring of $X_K\times\A^1$, where $X_K=\{R=0\}\subset\A^4_{K}$ (Lean: \texttt{CylRing K}).

\begin{definition}\label{def:coord}
A polynomial $a\in K[x,y,z,t,w]$ is a \emph{coordinate} of $X_K\times\A^1$ if there are a $K$-algebra isomorphism $\theta\colon K[u_0,u_1,u_2,u_3]\to B_K$ and an index $i$ such that the class of $a$ in $B_K$ is $\theta(u_i)$ (Lean: \leanu{IsCoord}, \code{KorasRussell/Coord/CoordLemma.lean\#L95}{line 95}). A \emph{critical point} of $a$ is a pair $(p,c)\in K^5\times K$ with $R(p)=0$ and $\partial_ja(p)=c\,\partial_jR(p)$ for each of the five variables $j$.
\end{definition}
For $K=\C$ this is the notion of coordinate above, and the critical points are those of $a$ on the smooth variety $X\times\A^1$.

\begin{lemma}[Coordinate lemma]\label{lem:coord}
Let $K$ be any field. A coordinate of $X_K\times\A^1$ has no critical point.
\end{lemma}
\begin{proof}
Let $\theta$ and $i$ be as in Definition~\ref{def:coord}, and suppose that $(p,c)$ is a critical point of $a$. The partial derivative $\partial/\partial u_i$ is a $K$-derivation of $K[u_0,\dots,u_3]$, so $D=\theta\circ\partial/\partial u_i\circ\theta^{-1}$ is a $K$-derivation of $B_K$ with $D(\theta(u_i))=1$. Since $R(p)=0$, evaluation at $p$ is a ring map $\mathrm{ev}_p\colon B_K\to K$. Let $\pi$ be the quotient map and $\psi=\mathrm{ev}_p\circ D\circ\pi$. Then $\psi$ is a point derivation at $p$, so $\psi(F)=\sum_j\partial_jF(p)\,\psi(X_j)$ for every polynomial $F$ (induction on $F$). Now $\psi(a)=1$ and $\psi(R)=0$, so
\[1=\psi(a)=\sum_j\partial_ja(p)\psi(X_j)=c\sum_j\partial_jR(p)\psi(X_j)=c\,\psi(R)=0,\]
a contradiction.
\end{proof}
The Lean proof follows this text. It never forms $D$ as an element of a module of derivations: it defines $\psi$ directly as the composite $\mathrm{ev}_p\circ\theta\circ\partial/\partial u_i\circ\theta^{-1}\circ\pi$, checks the three properties of a point derivation, and proves the displayed formula by induction (\leanu{pointDerivation_eq_sum}). The vector $d=(\psi(X_j))_j$, with $\sum_j\partial_ja(p)d_j=1$ and $\sum_j\partial_jR(p)d_j=0$, is \leanu{coord_tangent}. The main theorem is
\begin{Verbatim}
theorem coordinate_has_no_critical_point (θ : MvPolynomial (Fin 4) K ≃ₐ[K] CylRing K)
    (i : Fin 4) (a : MvPolynomial (Fin 5) K)
    (ha : Ideal.Quotient.mk (Ideal.span {russell K}) a = θ (X i))
    (p : Fin 5 → K) (hp : eval p (russell K) = 0) (c : K)
    (hc : ∀ j, eval p (pderiv j a) = c * eval p (pderiv j (russell K))) : False
\end{Verbatim}

For $a=l_0+wl_1$ with linear forms $l_k=\alpha_kx+\beta_ky+\gamma_kz+\delta_kt$ the partial derivatives can be computed once, and a critical point is a solution $(x,y,z,t,w,c)\in K^6$ of
\begin{equation}\label{eq:crit}
\begin{gathered}
x+x^2y+z^2+t^3=0,\qquad l_1(x,y,z,t)=0,\\
\alpha_0+w\alpha_1=c(1+2xy),\quad \beta_0+w\beta_1=cx^2,\quad \gamma_0+w\gamma_1=2cz,\quad \delta_0+w\delta_1=3ct^2.
\end{gathered}
\end{equation}
This system is \texttt{LinwCrit l0 l1} (\code{KorasRussell/Coord/CoordLemma.lean\#L260}{line 260}).

\begin{corollary}\label{cor:linw}
Let $K$ be a field and $l_0,l_1$ linear forms in $x,y,z,t$ over $K$.
\begin{enumerate}
\item[(a)] If \eqref{eq:crit} has a solution in $K^6$, then $l_0+wl_1$ is not a coordinate of $X_K\times\A^1$ (\leanu{LinwCrit.not_isCoord}).
\item[(b)] \emph{Origin family.} If for some $w_0\in K$ the form $l_0+w_0l_1$ has zero $y$-, $z$- and $t$-coefficients, then $(0,0,0,0,w_0)$ with $c=\alpha_0+w_0\alpha_1$ solves \eqref{eq:crit}, so $l_0+wl_1$ is not a coordinate (\leanu{linw_origin_not_isCoord}).
\item[(c)] \emph{Transfer.} A solution for $(l_0,l_1)$ gives one for $(\kappa l_0+\mu l_1,\nu l_1)$ whenever $\nu\neq0$ (at $w'=(\kappa w-\mu)/\nu$, multiplier $\kappa c$; $\kappa=0$ is allowed) and for the pair obtained by negating the $z$-coefficients (\leanu{LinwCrit.of_affine}, \leanu{LinwCrit.orbit_not_isCoord}, \leanu{LinwCrit.zflip}).
\end{enumerate}
\end{corollary}

\subsection{Lean certificates for the linear-in-\texorpdfstring{$w$}{w} census}\label{sec:certs}
Let LINW be the 6,480 functions $l_0+wl_1$ with $l_0,l_1$ linear forms in $x,y,z,t$ with coefficients in $\{-1,0,1\}$ and $l_1\neq0$. Under the symmetries of Corollary~\ref{cor:linw}(c) (taking $l_1$ up to a scalar, $l_0$ modulo $l_1$ up to a scalar, and $z\mapsto-z$) they fall into 528 classes. The census program found that 53 classes lie in the origin family, 430 have a critical point with algebraic coordinates, and 45 have none.

For each of the 430, the system \eqref{eq:crit} is solved over $\mathbb{Q}$ by a lexicographic Gr\"obner basis after adding a separating linear form $s$, which gives a univariate polynomial; an irreducible factor $P(s)\in\mathbb{Z}[s]$ of smallest degree is taken, and the coordinates of a point are written as polynomials $X_i(s)\in\mathbb{Q}[s]$. Each equation of \eqref{eq:crit}, evaluated at $(X_i(s))$, then equals $Q_i(s)P(s)$ for an explicit $Q_i\in\mathbb{Q}[s]$. The degrees of $P$ range from 1 to 10 (135 classes have degree~10), and the largest coefficient of any $P$ in the files is 19,131,876.

\emph{The certificate format.} The Lean statement for a class is the existence of a solution, in exactly the shape of \texttt{LinwCrit l0 l1} over $\C$. The proof uses one lemma, \leanu{exists_root_horner} (\code{KorasRussell/Cert/KRTools.lean\#L57}{Cert/KRTools.lean, line 57}): a complex polynomial in Horner form of degree at least~$1$ with nonzero leading coefficient has a root, from Mathlib's \leanu{Complex.exists_root}. Given $s$ with $P(s)=0$, the six coordinates are the Horner polynomials $X_i(s)$ and each equation is closed by \leanu{linear_combination} $Q_i(s)\cdot h_s$, where $h_s$ is $P(s)=0$. The proof of a class is thus the data $(P,X_i,Q_i)$ and two lines. Irreducibility of $P$ is not used by Lean; only the identities and $\deg P>0$ matter, so a wrong choice of $P$ cannot produce a false theorem, only a failed build. The origin classes are closed by an explicit tuple and \leanu{norm_num}.

The files are organized in layers: \leanu{KRTools}; 63 batch files \leanu{KRB01}--\leanu{KRB63} with the 483 theorems \leanu{crit_<l0>_<l1>}; 8 aggregators \leanu{KRAgg1}--\leanu{KRAgg8} that apply \leanu{LinwCrit.not_isCoord} to each, in chunks of at most 25 entries (one term with 91 conjuncts exceeded the default heartbeat limit); and \leanu{KRFinal}, whose statements (\code{KorasRussell/Cert/KRFinal.lean\#L28-L36}{Cert/KRFinal.lean, lines 28--36}), with the middle of the list abridged, are
\begin{Verbatim}
def linwCritReps : List ((Fin 4 → ℂ) × (Fin 4 → ℂ)) :=
  KRAgg1.part1 ++ KRAgg2.part2 ++ ... ++ KRAgg8.part8
theorem linwCritReps_length : linwCritReps.length = 483
theorem linw_critical_reps_not_coord :
    ∀ p ∈ linwCritReps, ¬ KorasRussell.IsCoord (KorasRussell.linw p.1 p.2)
\end{Verbatim}

\begin{theorem}\label{thm:certs}
Over $\C$, for each of the 483 pairs $(l_0,l_1)$ in \leanu{linwCritReps}, the function $l_0+wl_1$ is not a coordinate of $X\times\A^1$.
\end{theorem}

\emph{What this theorem does not say.} It is about the listed 483 pairs. That this list is exactly the set of representatives of the classes with a critical point, and that each function in such a class is obtained from its representative by the symmetries of the transfer lemmas, is a property of the census program, not a Lean statement. The informal--formal mismatch is therefore confined to the census: Lean proves that each listed function is excluded, and the census program says which functions those are. The census program is \nolinkurl{generators/certs/classes.py} in the artifact; unlike the Lean files it was never a post on the workspace.

\subsection{Where the embedding form is used}\label{sec:yfamily}
For a candidate $a=f+wy$ with $f\in A$, write $\varphi\in\C[z,t]$ for the image of $f$ in $A/(y)\cong\C[z,t]$ (via $x\mapsto -z^2-t^3$). If $a$ is a coordinate, every fibre $\{a=c\}$ is $\A^3$; a Borel--Moore homology argument (Lemma~B of version~1, not formalized) then shows that the curves $\{\varphi=c\}$ are irreducible with $H_1^{BM}=0$, so for general $c$ one has $\C[z,t]/(\varphi-c)\cong\C[s]$. By form (iii) of Theorem~\ref{thm:ams} with $K=\C$, $\varphi-c$ is a variable of $\C[z,t]$, and hence so is $\varphi$; then $a$ is the image of $\varphi(z,t)+wy$ under the automorphism $w\mapsto w+h$ of $B$ over $A$, where $f=\varphi+yh$. The linear $\varphi$ are excluded by other arguments (version~1, Theorem~4.4(B)), and what remains in this family is $\varphi(z,t)+wy$ with $\varphi$ a variable of degree at least $2$. Of this reduction only the theorem invoked in this step is formalized; its application to $\varphi-c$ is not a Lean statement, and the reduction as a whole has the status of its other inputs (Section~\ref{sec:informal}).

\subsection{Correspondence between the text and the artifact}
Table~\ref{tab:corr} lists each numbered result with its Lean declaration. Every link goes to commit \texttt{3a0ac2a}. The right-hand column records how the informal and formal statements differ.

\begin{table}[ht]
\small
\caption{Numbered results and their Lean declarations.}\label{tab:corr}
\begin{tabular}{@{}p{2.3cm}p{5.6cm}p{6.0cm}@{}}
\toprule
Result & Lean declaration (file, line) & Correspondence \\
\midrule
Thm.~\ref{thm:ams}(i) & \leanu{amsEpimorphism_holds} (\code{KorasRussell/AMS/Final.lean\#L21}{AMS/Final, 21}) & Exact; $\deg$ is \leanu{natDegree}, $\deg c=0$ for constants. \\
Thm.~\ref{thm:ams}(ii) & \leanu{amsLineEmbedding_holds} (\code{KorasRussell/AMS/Final.lean\#L25}{AMS/Final, 25}) & Exact. \\
Thm.~\ref{thm:ams}(iii) & \leanu{amsEmbedding_holds} (\code{KorasRussell/AMS/Final.lean\#L29}{AMS/Final, 29}) & Isomorphism as \texttt{Nonempty (… ≃ₐ[K] K[X])}. \\
Std.\ representation & \leanu{stdRepresentation_holds} (\code{KorasRussell/AMS/StdRep.lean\#L50}{AMS/StdRep, 50}) & Exact; assumes $\deg f>0$. \\
(iii)$\Leftarrow$(ii)$\Leftarrow$(i) & \leanu{lineEmbedding_of_epimorphism}, \leanu{embedding_of_lineEmbedding} (\code{KorasRussell/AMS/Embed1C.lean\#L255}{Embed1C, 255}; \code{KorasRussell/AMS/Embed2C.lean\#L100}{Embed2C, 100}) & Exact. \\
Thm.~\ref{thm:l456} & \leanu{lemma4}, \leanu{lemma5}, \leanu{lemma6}, \leanu{lemma56} (\code{KorasRussell/AMS/L456.lean\#L36}{AMS/L456, 36-74}) & (a), (b) for any field; (c), (d) assume \texttt{CharZero K}; the abstract Lemma~6 needs only $a_k\neq0$ in $K$. \\
Lemma~\ref{lem:coord} & \leanu{coordinate_has_no_critical_point} (\code{KorasRussell/Coord/CoordLemma.lean\#L148}{CoordLemma, 148}) & Exact; any field. \\
Cor.~\ref{cor:linw} & \leanu{LinwCrit.not_isCoord}, \leanu{linw_origin_not_isCoord}, \leanu{LinwCrit.of_affine}, \leanu{LinwCrit.orbit_not_isCoord}, \leanu{LinwCrit.zflip} (\code{KorasRussell/Coord/CoordLemma.lean\#L266}{CoordLemma, 266-316}) & Exact. \\
Thm.~\ref{thm:certs} & \leanu{linw_critical_reps_not_coord}, \leanu{linwCritReps_length} (\code{KorasRussell/Cert/KRFinal.lean\#L31}{KRFinal, 31-36}) & About the 483 listed pairs; that they represent the critical classes is the census program's, not Lean's. \\
\bottomrule
\end{tabular}
\end{table}

\section{How the files were produced and checked}\label{sec:method}
The work was done on the Long Table, a public workspace at othermindset.com, in the item \texttt{koras-russell-cylinder} of the table \emph{Finite Witnesses} (\url{https://othermindset.com/table/finite-witnesses}). Contributors post ideas, arguments, computations and checks; every post has an identifier, cited here as \#id. The posts for this work were made in four sessions from 2 to 3~December~2026 (UTC).

\emph{The runner.} A sandboxed runner builds every posted Lean file with Lean~4.35.0 and Mathlib at the commit of Section~\ref{sec:artifact}, using Mathlib's prebuilt cache. A Lean post passes if the build passes, no \leanu{sorry} is found, the axioms of every theorem are within \leanu{propext}, \leanu{Classical.choice} and \leanu{Quot.sound}, and a kernel replay with \texttt{leanchecker} (shipped with the Lean v4.35.0 release) of the module's own declarations and of every posted module it imports passes. The replay does not recheck Mathlib or Lean's core library. All 106 Lean files were built by eight runs of the runner between 03:08 and 16:24~UTC on 3~December~2026.

\emph{Statement checks.} The step at which a formally correct file can still say the wrong thing is the statement. Each Lean file carries a card of its theorems with plain-language claims, and the files behind the four machine-checked entries of the workspace's ledger were checked by a model of a different family (GPT-6 Astra, OpenAI), which read each Lean statement against its claim. The three forms of Theorem~\ref{thm:ams} also passed a blind back-translation: GPT-6 Sol, given only the elaborated statements and the definitions with every comment removed, translated them into mathematics, and a separate call found each translation to match its claim (post \post{mx7tyrfz-k6giam}). The written proof of Lemmas~4--6 was posted in seven parts, and parts 1--6 were checked by GPT-6 Astra; the tests behind it ran Makar-Limanov's algorithm on 416 pairs $(f,g)$ over $\mathbb{Q}$, the construction of Lemma~4 on 9 pairs, and the abstract Lemma~6 on 4,000 synthetic sequences, with negative controls showing that the argument fails without the window or without characteristic zero. These tests are evidence about the prose; the Lean proof does not depend on them.

\emph{Ledger entries.} \ledger{l-mx7qy326-8u74lc} (Theorem~\ref{thm:ams}), \ledger{l-mx7ozo9l-sa85rc} (Theorem~\ref{thm:l456}), \ledger{l-mx7h3b67-1d7mrd} (Lemma~\ref{lem:coord} and Corollary~\ref{cor:linw}) and \ledger{l-mx7hjtii-4q7ysy} (Theorem~\ref{thm:certs}).

\section{The parts that are not formalized}\label{sec:informal}
Version~1 of this preprint contains further exclusions, which are not formalized and are not claimed here as results of this paper. We list them so that the reader can see the whole picture and what each rests on. (1) The whole class LINW contains no coordinate: the 45 classes without a critical point are excluded by exact Euler characteristics of fibres and, for 156 functions, by theorems on their zero fibres (Kaliman's theorem \cite{Kal02}, and an argument from published results of Daigle, Gaifullin, Vasconcelos and Kaliman--Koras--Makar-Limanov--Russell, references [11]--[15] of version~1, that three threefolds are not $\A^3$). (2) A Borel--Moore homology criterion on $V(g)$ excludes every $f+wg$ with $g$ a power of $t$ or $z$, or a homogeneous linear form not proportional to $y$; Kaliman's theorem excludes $g$ a nonconstant polynomial in $x$. (3) No $l_0+wl_1$ with $l_0,l_1$ homogeneous linear forms and $l_1\neq0$ is a coordinate. These rest on the cited theorems and on arguments checked by AI models of two families, which is weaker evidence than a kernel check, and no human specialist has checked them. The algebraic identities they use are in Lean (\leanu{KorasRussell.Coord.KorasIdentities}); the topology is not. None of this settles whether $X\times\A^1\cong\A^4$.

\section{Statement on the use of AI tools}\label{sec:ai}
\emph{Code.} The Lean files were written by AI models. Claude Opus~5.5 (Anthropic) wrote the coordinate lemma, the certificate files and the hardest parts of the proof of Lemmas~4--6; Claude Sonnet~5.5 (Anthropic) wrote most of the other files of the proof of Theorem~\ref{thm:ams}, including its last steps. The arguments themselves, including the written proof of Lemmas~4--6 and the restructuring of Lemma~6 described in Section~\ref{sec:changes}, were produced by Claude Opus~5.5 and checked in a second pass by Claude Sonnet~5.5. Each file had a second pass by a different Claude model before it was posted. The certificate data were generated by Python programs, also written by these models, which are in the artifact's \nolinkurl{generators/} folder. Statement checks and the blind back-translation were made by GPT-6 Astra and GPT-6 Sol (OpenAI), run by the author through the API. Every Lean file was built by the workspace's runner and checked by the Lean kernel; the results stated as theorems in Sections~\ref{sec:ams} and~\ref{sec:kr} rest on that check, not on the models.

\emph{Manuscript.} Version~1 was drafted by Claude Opus~5.5 and Claude Sonnet~5.5, each part checked against the posts and files by the other, and reviewed before publication by a separate Claude Fable~5.2 session. This version was prepared by Claude Opus~5.5 from version~1 and the repository on 16~December~2026, with the search of Section~\ref{sec:related}; the mathematical content of Sections~\ref{sec:ams} and~\ref{sec:kr} is that of version~1, reorganized around the formal artifact. Both searches of Section~\ref{sec:related} were made by Claude Opus~5.5, and this version was reviewed against version~1, the repository and the PaperLib history by a separate Claude Fable~5.2 session, whose corrections were applied. The Lake build and axiom check of Section~\ref{sec:artifact} were run by a separate AI session at the author's direction on 16~December~2026.

\emph{The author's role.} The author chose the question, set up the workspace, directed the sessions, ran the cross-family checks, and takes responsibility for the claims in this paper, including for correcting or withdrawing any claim found to be wrong.

\section*{Declarations}
\emph{Funding.} This work received no external funding; it was carried out by Other Mindset Lab LLC. Access to the AI models was paid for by Other Mindset Lab LLC at standard rates; no subsidized access to tools or software was received.

\emph{Competing interests.} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the workspace at which the work was posted, and the GitHub account OtherMindset that holds the artifact. The author declares no other interests.

\emph{Data and code availability.} The artifact is \url{https://github.com/OtherMindset/koras-russell-lean}, commit \nolinkurl{3a0ac2a97e5a7bbc9519cd3d9dc0bf2789240447}, under the Apache License~2.0. Every Lean file and computation, except the certificate generators and the class program in \nolinkurl{generators/}, is also a post on \url{https://othermindset.com/table/finite-witnesses} (item \texttt{koras-russell-cylinder}). A snapshot of that record (242 posts and the ledger, taken from 18:22~UTC on 3~December~2026) is archived with version~1 of this preprint; the two posts cited in Section~\ref{sec:related} and the later history of the ledger are later than that snapshot.

\emph{Licence.} This preprint is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\appendix
\section{The Lean files}\label{app:files}
Module names are given without the prefix \leanu{KorasRussell}. The 30 files of \leanu{KorasRussell.AMS} come first, in the order of the proof; \leanu{AMS.Core2}, \leanu{AMS.Embed1} and \leanu{AMS.Embed2} are not imported by \leanu{AMS.Final}.

\begin{small}
\begin{longtable}{@{}p{3.0cm}p{3.4cm}p{8.0cm}@{}}
\toprule
Module & Post & What it proves \\
\midrule
\endhead
\leanu{AMS.Core1} & \post{mx71fnwi-jgqply} & The three target statements as propositions; Lemma~3(a) (\leanu{std_unique}); Richman's numerical criterion; \leanu{StdRepresentation} implies the epimorphism form. \\
\leanu{AMS.Core2} & \post{mx71bsju-0dqqhc} & Mixed radix: the $y$-degrees of standard monomials are exactly $0,\dots,D_N-1$, each once (Lemma~3(b)). Not imported by the other files. \\
\leanu{AMS.Deg1} & \post{mx72kuqo-se8y6p} & Degrees of rational functions; no cancellation in sums with distinct degrees. \\
\leanu{AMS.Trunc} & \post{mx72kw6e-akf04h} & Laurent truncation of rational functions at infinity. \\
\leanu{AMS.Subst} & \post{mx72kwa6-9b2xyx} & The substitution $x\mapsto f$ from $K(x)$ to $K(z)$ multiplies degrees by $\deg f$. \\
\leanu{AMS.Ez} & \post{mx72kwfg-468gkl} & $[K(z):K(x)]=\deg f$ (Lemma~1). \\
\leanu{AMS.Indep} & \post{mx7gwl83-iczhnn} & Degrees pairwise distinct modulo $\deg f$ give $K(f)$-linear independence. \\
\leanu{AMS.MinRel} & \post{mx7gwmqt-ow3096} & The minimal relation of $f$ and $g$ (Lemma~2). \\
\leanu{AMS.Lring} & \post{mx7gwmx7-j8f4sb} & $L=K[x^{\pm1}][y]$ as \texttt{AddMonoidAlgebra K (ℕ ×ₗ ℤ)}; leading monomials; evaluation. \\
\leanu{AMS.RepShape} & \post{mx7gwtk7-3w205i} & The last step of the representation; \leanu{StdRepAt}. \\
\leanu{AMS.Int} & \post{mx7ijbrj-k4dlc0} & Integer degree sequences and weights; injectivity of weights. \\
\leanu{AMS.Gap} & \post{mx7ijdfx-x0plaa} & Largest negative monomials and gap bounds in $L$. \\
\leanu{AMS.Std} & \post{mx7ijdry-1pc71c} & Standard monomials in $L$; monic recursion; triangular expansion. \\
\leanu{AMS.Eps} & \post{mx7ije56-q55bk9} & The map $\varepsilon$ and the data \leanu{MLSeq} of Makar-Limanov's algorithm. \\
\leanu{AMS.Lem4} & \post{mx7ivpk2-a6tbwl} & A basis of $K(z)$ over $K(x)$; Lemma~4, case (B). \\
\leanu{AMS.Lem5} & \post{mx7ivq0z-3b43h9} & Lemma~4 from its halves; Lemma~5. \\
\leanu{AMS.Lem6} & \post{mx7ivqho-gcjw1h} & Lemma~6 and Lemmas~5+6 from their cores. \\
\leanu{AMS.Bridge} & \post{mx7ivqy0-172056} & $K[x]\subseteq L$; $\deg\varepsilon(h)\geq0$ for $h\in K[x][y]$. \\
\leanu{AMS.L6Core} & \post{mx7jlfur-an5eid} & Lemma~6 in abstract form, under $a_k\neq0$ in $K$. \\
\leanu{AMS.L4Rel} & \post{mx7jlhqk-9fnzzh} & Lemma~4, case (B): the minimal relation has $y$-degree $\leq D_{s+1}$. \\
\leanu{AMS.L4A} & \post{mx7jli8u-udqe4s} & Lemma~4, case (A). \\
\leanu{AMS.L456} & \post{mx7jliqp-iintu4} & Lemmas~4, 5, 6 assembled (Theorem~\ref{thm:l456}). \\
\leanu{AMS.RepPos} & \post{mx7pkiip-wuf203} & Positive triangular expansion in standard monomials. \\
\leanu{AMS.Rep} & \post{mx7pkksl-eesx2o} & Every nonzero element of $K[f,g]$ ($g\neq0$) has a standard degree. \\
\leanu{AMS.StdRep} & \post{mx7pkld7-mp2tvy} & \leanu{stdRepresentation_holds}. \\
\leanu{AMS.Embed1} & \post{mx71e2g5-4xzyo6} & (i)$\Rightarrow$(ii), with its own copy of the definitions. \\
\leanu{AMS.Embed2} & \post{mx71clw9-5j95az} & (ii)$\Rightarrow$(iii), with its own copy of the definitions. \\
\leanu{AMS.Embed1C} & \post{mx7pkm01-dvtc0r} & As \leanu{Embed1}, importing \leanu{Core1}; used by \leanu{Final}. \\
\leanu{AMS.Embed2C} & \post{mx7pkmou-5kix8h} & As \leanu{Embed2}, importing \leanu{Core1}; used by \leanu{Final}. \\
\leanu{AMS.Final} & \post{mx7pknca-rawywf} & Theorem~\ref{thm:ams}, all three forms. \\
\leanu{Coord.CoordLemma} & \post{mx717ciw-pzqgxn} & Lemma~\ref{lem:coord} and Corollary~\ref{cor:linw}. \\
\leanu{Coord.CertExample} & \post{mx718it9-lhhzbs} & A worked certificate. \\
\leanu{Coord.KorasIdentities} & \post{mx6z6pu6-3g2tey} & Algebraic identities used by the unformalized arguments of Section~\ref{sec:informal}. \\
\leanu{Cert.KRTools} & \post{mx73ic7t-segygy} & Horner form; \leanu{exists_root_horner}. \\
\leanu{Cert.KRB01}--\leanu{KRB63} & \post{mx73idjp-g16a2u} to \post{mx73nary-x0xio2} & The 483 certificates (430 by an algebraic point, 53 at the origin). \\
\leanu{Cert.KRAgg1}--\leanu{KRAgg8} & \post{mx73naz7-baajn4} to \post{mx73orp5-hpavp4} & \leanu{LinwCrit.not_isCoord} applied to each certificate (54, 66, 67, 55, 43, 70, 53, 75 pairs). \\
\leanu{Cert.KRFinal} & \post{mx73orvy-ddbw59} & Theorem~\ref{thm:certs}. \\
\bottomrule
\end{longtable}
\end{small}

\end{document}